\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,microtype,xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\hypersetup{pdftitle={Logarithmic upper-tail asymptotics for QuickXsort},pdfauthor={Christopher D. Long}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\E}{\mathbb E}
\DeclareMathOperator{\Var}{Var}

\newcommand{\R}{\mathbb R}

\newcommand{\norm}[1]{\left\lVert #1\right\rVert}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\title{Logarithmic upper-tail asymptotics\\for QuickXsort}
\author{Christopher D. Long}
\date{8 December 2026}
\begin{document}
\maketitle

\begin{abstract}
We estimate the upper tails of the periodic limit laws for QuickXsort
with a fixed median sample of size $2h-1$ and a fixed positive buffer
ratio. Uniformly in the logarithmic phase, the log probability above
$x$ equals $-hx(\ln x+\ln\ln x-1+\ln(h/C))+o(x)$, where
$C=(2\Gamma(2h)/\Gamma(h))^{1/h}$. A two-sided integral estimate
has error $O(\ln x)$ and separates the cost of the entropy term in
the partition recurrence. The proof compares solutions of the survival
equation for a perpetuity whose multiplier and additive term are
dependent. For independent subcalls, a Lipschitz external mean profile
and specified moment bounds, we obtain a quadratic Wasserstein error
of order at most $n^{-1/2}$. This transfers the logarithmic estimate
to finite inputs whenever $x$ tends to infinity and
$hx\ln x\le(1-\delta)\ln n$ for fixed $0<\delta<1$.
\end{abstract}

\section{The limit law and its upper tail}

QuickXsort~\cite{Quick,EWW} partitions about a pivot, sorts one side by
an external algorithm X and continues recursively on the other. If
the pivot remains near an extreme rank for many steps, most keys
stay in the recursive subproblem and repeatedly incur partition costs.
We study how unlikely a large total cost is, and how the loss from
each imperfectly extreme split accumulates in the tail probability.

Let $\lg=\log_2$, let $\ln$ be the natural logarithm, and put
\[
 H_2(z)=-z\lg z-(1-z)\lg(1-z),\qquad A(z)=1-H_2(z),
\]
with $0\lg0=0$. Subtraction of the leading cost $n\lg n$ leaves the
normalized partition toll $A(z)$ when the limiting recursive fraction
is $z$. This toll approaches one as $z$ tends to one. Our estimate
keeps the effect of its shortfall $H_2(z)$.

Fix $h\in\{1,2,\ldots\}$ and a buffer ratio $0<\alpha\le1$. The
limiting pivot fraction for the median of $2h-1$ sampled keys is a
$\operatorname{Beta}(h,h)$ variable $B$. Write
\[
 L=\min(B,1-B),\qquad r_0=\frac{\alpha}{1+\alpha},\qquad
 Z=\begin{cases}1-L,& L<r_0,\\ L,& L\ge r_0.\end{cases}
\]
Thus we recurse on the smaller side whenever it can serve as a
buffer of the required relative size for the larger one. By symmetry,
$Z$ has density $c z^{h-1}(1-z)^{h-1}$ on
$(r_0,1/2)\cup(1-r_0,1)$ and zero elsewhere, with
\begin{equation}\label{eq:c}
 c=\frac{2}{\mathrm B(h,h)},\qquad
 C=(c\Gamma(h))^{1/h}=\left(\frac{2\Gamma(2h)}{\Gamma(h)}\right)^{1/h}.
\end{equation}
For $\alpha=1$ only the second interval remains. The neighborhood of
one in the support is essential to the estimate.

Let $Z_i$ be independent copies of $Z$, $P_0=1$,
$P_j=\prod_{i=1}^j Z_i$ and $p_i=P_{i-1}(1-Z_i)$. For a bounded
measurable one-periodic function $\Pi$ set
\begin{equation}\label{eq:series}
 Y=\sum_{i\ge1}P_{i-1}A(Z_i),\qquad
 Y_\theta=Y+\sum_{i\ge1}p_i\Pi(\theta+\lg p_i),\qquad\theta\in\R .
\end{equation}
The variable $Y$ is the perpetuity obtained by setting the profile
to zero. At $\alpha=1/2$, \eqref{eq:series} is the series of
Ischebeck, Lesny and Neininger~\cite[eqs.~(2), (10)--(11)]{ILN}.
Their Theorem~6 uses a family of laws indexed by the phase $\lg n$
modulo one for QuickMergesort with a fixed sample. We first analyze
the series itself. Section~\ref{sec:finite} gives conditions under
which its tail estimate holds for the actual normalized cost.

\subsection{Two-sided estimates}

Set $b=1/\ln 2$. For $v\ge v_0>eC/h$, define $s(v)$ to be the
unique solution greater than $h$ of
\begin{equation}\label{eq:s}
 vs(v)e^{-s(v)/h}=C .
\end{equation}
Indeed $s e^{-s/h}$ decreases from $h/e$ to zero for $s\ge h$.
Define
\begin{equation}\label{eq:I}
 I(x)=\int_{v_0}^x s(v)\,dv
       +bh\int_{v_0}^x\frac{\ln(vs(v))}{v}\,dv .
\end{equation}
Changing the lower limit only changes $I$ by a constant.

\begin{theorem}\label{th:tail}
For each fixed $h,\alpha$ as above and each bounded measurable
one-periodic profile, as $x\to\infty$, uniformly in $\theta$,
\begin{equation}\label{eq:main}
 \ln\Pr(Y_\theta>x)=-I(x)+O(\ln x).
\end{equation}
For the zero profile one more coefficient is determined. With
$\psi=\Gamma'/\Gamma$ and
$a_*=bh(2-\psi(h+1))-h/2$, we have
\begin{equation}\label{eq:core}
 \ln\Pr(Y>x)=-I(x)-a_*\ln x+o(\ln x).
\end{equation}
\end{theorem}

The error in~\eqref{eq:main} allows a polynomial factor in probability.
The uniformity is over phase with the sample size and buffer ratio
fixed. At $\alpha=0$ we have $Z\le1/2$ and $Y_\theta$ is bounded by
$2+\sup|\Pi|$ in absolute value.

Taking logarithms in~\eqref{eq:s} gives
$s/h=\ln v+\ln s-\ln C$. Thus $s\sim h\ln v$, and a second substitution
gives $s(v)=h(\ln v+\ln\ln v+\ln(h/C))+o(1)$. Consequently
\begin{equation}\label{eq:three}
 \ln\Pr(Y_\theta>x)
 =-hx\bigl(\ln x+\ln\ln x-1+\ln(h/C)\bigr)+o(x).
\end{equation}
Here $\int_{v_0}^x\ln\ln v\,dv=x\ln\ln x+o(x)$ by integration by
parts. Keeping the first integral of~\eqref{eq:I} intact resolves
the second, which comes from the entropy loss. In fact
\[
 \int_{v_0}^x \frac{\ln(vs(v))}{v}\,dv
 =\tfrac12(\ln x)^2+\ln x\ln\ln x+O(\ln x).
\]
This follows by integrating $\ln v+\ln\ln v+O(1)$ against $dv/v$.
For a uniform pivot $C=2$, and for the median of three $C=\sqrt{12}$.

\subsection{Relation to prior work}
Theorem numbers for \cite{AD,FH,FHQQ,HW,II,LK} follow the cited preprints.

Hitczenko and Weso{\l}owski~\cite[Theorem~4]{HW} obtained the leading
logarithmic equivalent for beta-like multipliers with constant toll.
The dependent case here already falls within the leading-order theory
of Alsmeyer and Dyszewski~\cite[Theorem~4.1]{AD}.
In fact $Y$ has finite second moment by geometric summation in $L^2$.
Centering gives a single multiplier $Z\in(0,1)$ and a bounded centered
toll $A(Z)-(1-Z)\E Y$ with essential supremum one.
The probability of $Z>1-\epsilon$ is asymptotic to
$c\epsilon^h/h$. Conditioning on the toll exceeding any fixed number
in $(0,1)$ preserves this exponent because all sufficiently large $Z$
satisfy the condition. These are the endpoint conditions in
\cite[eqs.~(21)--(22)]{AD}. The resulting leading term $-hx\ln x$
is unchanged under a bounded shift.
Iksanov and Iksanov~\cite[Theorem~1.2]{II} give probability equivalents
for a class of Dickman-like perpetuities under independence of the
multiplier and toll and with a beta multiplier having second parameter
one. Here the entropy toll is a function of the multiplier.

For $h=1$, equation~\eqref{eq:s} coincides with the implicit equation in
Fill and Hung's refined upper bound for QuickSort~\cite[Theorem~1.3]{FH}.
Their recursion has two children. For QuickQuant, Fill and
Hung~\cite[Theorems~9.2, 10.1 and 11.2]{FHQQ} give two logarithmic terms
and a transfer to finite inputs with a probability ratio in their range.
See also their finite-input analysis of QuickSort~\cite[Theorem~3.3]{FH}
and P{\l}echa's study of a maximum over two branches in worst-case
Quickselect~\cite{Plecha}. For QuickXsort itself, Edelkamp, Wei\ss{} and
Wild~\cite[Proposition~4.5]{EWW} bound deviations above the external
worst case plus $6n$ for square-root sampling. We keep the sample fixed.
The one-branch survival equation yields both sides of~\eqref{eq:main},
including the entropy integral, and permits direct calculation of
the coefficient in~\eqref{eq:core}.

The local dependence criterion in Le Bihan and Ko{\l}odziejek
\cite[Definitions~3.2, 3.5, 3.7 and Theorem~6.1]{LK} also illustrates
why the endpoint needs care. On the scale $t\ln t$ their local
dependence measure here is
\[
 \lim_{t\to\infty}\frac{-\ln\Pr(Zty+A(Z)>t)}{t\ln t}
 =\begin{cases}
   \infty,&0\le y<1,\\
   0,&y\ge1 .
 \end{cases}
\]
At $y=1$ the probability lies between those of $1-Z<1/(2t)$
and $1-Z<1/t$ for large $t$. Hence the transform in their
Definition~3.5 is the identity on $[0,\infty)$ and the admissibility
condition fails at this scale.

\section{Comparison in the survival equation}\label{sec:proof}

By the triangle inequality,
\[
 \norm{\sum_{i\ge1}P_{i-1}}_2
 \le\sum_{j\ge0}(\E Z^2)^{j/2}<\infty .
\]
In particular $P_i\to0$ almost surely, and the weights
$p_i=P_{i-1}-P_i$ sum to one. Thus $|Y_\theta-Y|\le\sup|\Pi|$
simultaneously for all phases. It suffices to estimate the tail of $Y$
and control bounded shifts of the threshold.

The first summand gives the identity in distribution
\begin{equation}\label{eq:core-rec}
 Y\ \stackrel{d}{=}\ A(Z)+ZY',
\end{equation}
where $Y'$ has the law of $Y$ and is independent of $Z$.
The survival function $g(x)=\Pr(Y>x)$ is positive for every finite
$x$. Indeed the first $k$ terms tend to $k$ as the first $k$ fractions
approach one, and the remaining terms are nonnegative.
Also $g$ is continuous. For fixed $Y'$ the right side of
\eqref{eq:core-rec} is strictly convex as a function of $Z$, so each
level has at most two preimages and hence conditional probability zero.

Set $y=(1-Z)/Z$ and $D(y)=(1+y)\ln(1+y)-y\ln y$.
Using $H_2(Z)/Z=bD(y)$ gives $g=Kg$ with
\begin{equation}\label{eq:K}
 (KF)(x)=\E F(m+d),\qquad m=x-1,\qquad d=my+bD(y).
\end{equation}
In particular $d\ge0$ for $x\ge1$. Near zero $y$ has density
$c y^{h-1}(1+y)^{-2h}$ by~\eqref{eq:c}. The term $my$ reflects
the loss of recursive size and $bD(y)$ the loss of toll.

\subsection{The sign of the comparison error}

For each fixed real $a$, put
\begin{equation}\label{eq:barrier}
 S_a(v)=s(v)+\frac{bh\ln(vs(v))+a}{v},\qquad
 F_a(x)=\exp\left(-\int_{v_0}^x S_a(v)\,dv\right)
       =e^{-I(x)}(x/v_0)^{-a}.
\end{equation}
We will compare $g$ with constant multiples of these functions.
For fixed $a$ the sign needed for this comparison follows from
an explicit limit.

\begin{lemma}\label{lem:res}
With $a_*$ as in Theorem~\ref{th:tail},
\[
 \lim_{x\to\infty}x\ln\frac{(KF_a)(x)}{F_a(x)}=a-a_* .
\]
\end{lemma}

\begin{proof}
Suppress the subscript $a$. Implicit differentiation gives
\[
 s'(v)=\frac{hs(v)}{v(s(v)-h)},\qquad
 S(v)\sim h\ln v,\qquad vS'(v)\longrightarrow h .
\]
In particular $0<S'(v)\le2h/v$ for all sufficiently large $v$.
Take $m=x-1$ in this range and let $p=S(m)>0$. Fix $\epsilon>0$
so small that the density stated after~\eqref{eq:K} applies for
$0<y<\epsilon$. For $y\ge\epsilon$, the ratio $F(m+d)/F(m)$
is at most $e^{-mp\epsilon}$ by monotonicity of $S$.

On $0<y<\epsilon$ put $r=mpy$. The exponential in the ratio separates as
\[
 \frac{F(m+d)}{F(m)}=\exp(-r-u-\eta),\quad
 u=bpD(y),\qquad
 \eta=\int_m^{m+d}(S(v)-p)\,dv,\quad 0\le\eta\le hd^2/m .
\]
Let $T$ have the gamma density $r^{h-1}e^{-r}/\Gamma(h)$ for $r>0$.
Changing variables and writing $u,\eta$ as functions of $T$
through $y=T/(mp)$ yields
\begin{equation}\label{eq:gamma}
 \frac{(KF)(x)}{F(m)}
 =\frac{C^h}{(mp)^h}\,
 \E\!\left[\mathbf1_{\{T<mp\epsilon\}}
      (1+T/(mp))^{-2h}e^{-u-\eta}\right]
 +O(e^{-mp\epsilon}).
\end{equation}
The normalization is chosen so the term $my$ alone produces the
gamma density. We need the expectation to error $o(1/m)$.

Removing the density correction $(1+T/(mp))^{-2h}$ costs at most
$2h\E T/(mp)=o(1/m)$. Removing $e^{-\eta}$ also costs $o(1/m)$.
Indeed $m(1-e^{-\eta})\le hd^2$ and on the truncated range
$d=T/p+bD(T/(mp))$ tends to zero for fixed $T$ and is bounded
by $T+O(1)$ since $D$ is bounded there. Dominated convergence applies.

For the remaining factor, $D(y)=y(1-\ln y)+O(y^2)$ near zero, so
\[
 u=\frac{bT}{m}\left(1+\ln(mp)-\ln T+O(T/(mp))\right).
\]
The gamma law has $\E T=h$, $\E[T\ln T]=h\psi(h+1)$
by differentiation of the gamma integral, and finite second moments
of $T$ and $T\ln T$. The tails of each of these integrals above
$mp\epsilon$ decrease exponentially in $mp$. Thus over the truncated
range the integral of $u$ equals
\[
 \frac{bh}{m}\bigl(\ln(mp)+1-\psi(h+1)\bigr)+o(1/m)
\]
and the integral of $u^2$ is $O((\ln m)^2/m^2)$. Since $u\ge0$,
the inequality $0\le e^{-u}-1+u\le u^2/2$ justifies the expansion
even for large $T$. Substitution in~\eqref{eq:gamma} and expansion
of the logarithm now give
\begin{equation}\label{eq:before}
 \ln\frac{(KF)(x)}{F(m)}
 =h\ln C-h\ln(mp)
 -\frac{bh}{m}\bigl(\ln(mp)+1-\psi(h+1)\bigr)+o(1/m).
\end{equation}

To collect the terms of order $1/x$, use $vS'(v)\to h$ on $[x-1,x]$
and $S(x)\to\infty$ to obtain
\begin{align*}
 \ln\frac{F(m)}{F(x)}&=S(x)-\frac{h}{2x}+o(1/x),\\
 \ln(mp)&=\ln(xS(x))-\frac1x+o(1/x).
\end{align*}
For the second equality, $S(x)-p=O(1/x)$ and hence
$\ln(p/S(x))=o(1/x)$. By~\eqref{eq:s},
$\ln(xs(x))=s(x)/h+\ln C$. Therefore
$x\ln(S(x)/s(x))\to b$ and
$\ln(mp)=\ln(xs(x))+(b-1)/x+o(1/x)$.
Substitution in~\eqref{eq:before} cancels the leading terms by
\eqref{eq:s}. The term $bh\ln(xs(x))/x$ in $S(x)$ cancels the
logarithmic contribution from $u$. What remains after multiplication
by $x$ is
\[
 a-h/2-h(b-1)-bh(1-\psi(h+1))+o(1)=a-a_*+o(1),
\]
as claimed.
\end{proof}

\subsection{Two-sided comparison}

\begin{proof}[Proof of Theorem~\ref{th:tail}]
Fix $\varepsilon>0$ and set $a_\pm=a_*\pm\varepsilon$.
By Lemma~\ref{lem:res} there is $x_0>v_0+1$ such that
$KF_{a_+}>F_{a_+}$ and $KF_{a_-}<F_{a_-}$ on $[x_0,\infty)$.
Choose positive constants $c_+,c_-$ such that
\[
 c_+ F_{a_+}\le g\le c_- F_{a_-}
 \quad\text{on }[x_0-1,x_0].
\]
This is possible by positivity and continuity on that compact interval.

If $c_+F_{a_+}-g$ were positive somewhere on $[x_0-1,\infty)$,
it would attain a positive maximum at a finite $x>x_0$, since
both functions tend to zero. At that point the difference is strictly
less than its average under $K$, because $Kg=g$. All arguments in the
average belong to $[x_0-1,\infty)$ by~\eqref{eq:K}, contradicting
maximality. The same reasoning applied to $g-c_-F_{a_-}$ proves the
upper bound. No ordering between $x$ and the largest argument in the
average is required.

By~\eqref{eq:barrier} we have
\[
 -a_+-o(1)\le \frac{\ln g(x)+I(x)}{\ln x}\le -a_-+o(1).
\]
Letting $\varepsilon$ decrease to zero proves~\eqref{eq:core}.
Finally, for $M=\sup|\Pi|$,
\[
 g(x+M)\le\Pr(Y_\theta>x)\le g(x-M).
\]
Since $I'(x)\sim h\ln x$, either shift changes $I$ by $O(\ln x)$,
proving~\eqref{eq:main}.
\end{proof}

For a constant profile $\Pi\equiv q$, one has $Y_\theta=Y+q$.
Consequently the coefficient of $\ln x$ after subtraction of $-I(x)$
is $hq-a_*$. Thus even constant shifts change the answer on the scale
of the remainder in~\eqref{eq:main}.

\section{A quantitative transfer to finite inputs}\label{sec:finite}

Consider $n$ distinct keys. Above a fixed cutoff large enough to allow
the sample, take the median of a fresh uniform subset of $2h-1$ ranks.
Remove the pivot. Recurse on the smaller side if its size is at least
$\alpha$ times the size of the larger side, and on the larger side
otherwise. Sort the other side by X. Ties can be resolved
deterministically. We use the mathematical split rule and make no
space claim.

Write $R,S$ for the recursive and external sizes, with $R+S=n-1$.
Given these sizes, the two child costs must be independent with their
ordinary size-specific laws. Thus, writing $C_n$ for the total cost
and $X_m$ for the external cost,
\[
 C_n\ \stackrel{d}{=}\ C'_R+X_S+T_n,\qquad T_n=n+O(1).
\]
The prime denotes a fresh recursive call. We take the partition and
selection toll $T_n$ deterministic. The proof also allows a uniformly
bounded random discrepancy from $n$ provided the conditional child
laws are preserved. In the latter case the discrepancy may depend on
the children. Assume finite second moments for costs at fixed sizes,
with zero cost on empty inputs. For the external sort suppose that
\begin{equation}\label{eq:external}
 \E X_m=m\lg m+m\Pi(\lg m)+O(\sqrt{m+1}),\qquad
 \Var X_m=O(m+1)
\end{equation}
for a Lipschitz one-periodic profile $\Pi$. A term weighted by size
zero is taken to be zero throughout.

Let $Q_n=(C_n-n\lg n)/n$ for $n\ge1$ and $Q_0=0$.
Write $W_2$ for the infimum of the root mean square distance over
couplings of the indicated laws. For the half-buffer merge model
the following estimate quantifies the convergence in
\cite[Theorem~6, eq.~(12)]{ILN}, using the actual external profiles
specified below.

\begin{theorem}\label{th:rate}
Under the stated assumptions,
\begin{equation}\label{eq:rate}
 W_2(Q_n,Y_{\lg n})=O(n^{-1/2}).
\end{equation}
For each fixed $0<\delta<1$, uniformly as $x\to\infty$ with
$hx\ln x\le(1-\delta)\ln n$,
\begin{equation}\label{eq:finite}
 \ln\Pr(Q_n>x)=-I(x)+O(\ln x).
\end{equation}
\end{theorem}

\begin{proof}
Use $2h-1$ independent uniform points in $(0,1)$, taking their
median as $B$ in the definition of $Z$. Round each point up to a
multiple of $1/n$ to obtain a rank. On any collision redraw the
entire discrete sample without replacement independently. Conditional
on no collision the ordered list of rounded ranks is uniform among
ordered lists of distinct ranks. Thus this construction gives the
required discrete marginal. The collision probability is $O(1/n)$
for fixed $h$. Apart from collisions, the two child fractions before
assignment are within $1/n$ of $B,1-B$. The discrete rule compares
the smaller side with $r_0(n-1)$, so the branch can change only
within $O(1/n)$ of a switch point for $B$. Its density is bounded.
Consequently, off a root event of probability $O(1/n)$,
\begin{equation}\label{eq:couple}
 |R/n-Z|+|S/n-(1-Z)|=O(1/n).
\end{equation}

The series~\eqref{eq:series} has the exact decomposition, with
$W=1-Z$ and a copy $Y'$ of the phase process independent of the root,
\[
 Y_\theta=A(Z)+W\Pi(\theta+\lg W)+Z Y'_{\theta+\lg Z}.
\]
All phases of $Y'$ use the same future fractions. The sample paths
are Lipschitz with constant at most that of $\Pi$, because their
profile weights sum to one. Their supremum in absolute value has
finite second moment by the geometric bound in Section~\ref{sec:proof}.
For a bounded Lipschitz function $f$ the map
$u\mapsto u f(\theta+\lg u)$, extended by zero, is Lipschitz on
$[0,1]$ with constant at most $\sup|f|+b\operatorname{Lip}(f)$.
Indeed $\min(u,v)|\ln(u/v)|\le|u-v|$ for positive $u,v$.

Let $e_n=W_2(Q_n,Y_{\lg n})$ for $n\ge1$, and set $e_0=0$.
Given the root data and $R=r>0$, couple $Q'_r$ optimally to
$Y'_{\lg r}$. This can be done while preserving the whole process.
Draw that process first, then use the conditional law of the first
coordinate given the second in an optimal coupling at size $r$.
Such a coupling on the line is given by the two quantile functions
of a common uniform variable. Draw $X_S$ independently given the
sizes. A random toll discrepancy, if used, can now be drawn from
its conditional law given the split and child costs.

Put $u=R/n$, $v=S/n$ and $\theta=\lg n$. After normalization the
recurrence reads
\[
 Q_n=uQ'_R+v\Pi(\theta+\lg v)
      +1+u\lg u+v\lg v-\frac{\lg n}{n}+\mathcal E_n ,
 \qquad \norm{\mathcal E_n}_2=O(n^{-1/2}).
\]
Here the missing pivot gives $-\lg n/n$. The error bound follows by
conditioning on $S$ in~\eqref{eq:external} and including $(T_n-n)/n$.

Replacing $uQ'_R$ by $uY'_{\theta+\lg u}$ costs
$(\E[u^2e_R^2])^{1/2}$ in $L^2$. On the good event in~\eqref{eq:couple}
the two weighted profile and process terms can then be moved to
fractions $W,Z$ at cost $O(1/n)$ in $L^2$ by the Lipschitz estimate.
The entropy terms cost $O((\lg n)/n)$ there, using the modulus
$O(t\lg(1/t))$ of $u\lg u$ for small increments $t$. On the bad
event these differences are bounded in absolute value by a constant
plus twice the independent process envelope. Their $L^2$ norm with
the event indicator is thus $O(n^{-1/2})$. The triangle inequality
gives
\[
 e_n\le\bigl(\E[(R/n)^2 e_R^2]\bigr)^{1/2}+O(n^{-1/2}).
\]
Suppose inductively $e_m\le K_0/\sqrt m$ for $1\le m<n$.
Multiplying the inequality by $\sqrt n$ gives
$\sqrt n\,e_n\le K_0\sqrt{\E[R/n]}+O(1)$. The coefficient of $K_0$
tends to $\sqrt{\E Z}<1$ by~\eqref{eq:couple} and boundedness.
Choosing $K_0$ large enough also for the initial sizes proves~\eqref{eq:rate}.

An optimal coupling now gives $\Pr(|Q_n-Y_{\lg n}|>1)=O(1/n)$.
For a constant $K_1$ this implies
\[
 \Pr(Y_{\lg n}>x+1)-K_1/n
 \le\Pr(Q_n>x)\le
 \Pr(Y_{\lg n}>x-1)+K_1/n .
\]
By~\eqref{eq:three} both shifted tails are at least $n^{-1+\delta/2}$
eventually throughout the stated range. Thus the additive errors change
the logarithms by $o(1)$. Applying~\eqref{eq:main} at both shifts
and using $I'(x)=O(\ln x)$ gives~\eqref{eq:finite}.
\end{proof}

\subsection{The two merge examples}

We verify~\eqref{eq:external} for the two ordinary merge rules on
uniform permutations, with independent external calls as above.
See Chen, Hwang and Chen~\cite{CHC} for queue merging and Hwang, Janson
and Tsai~\cite{HJT} for the interpolation method for top-down merging.
The external profiles also enter the growing-sample analysis in
\cite{Long}. We include the estimates so the transfer does not depend
on any growing-sample limit.

A linear merge of lengths $l,r$ costs $l+r$ comparisons minus the last
run in the uniform interleaving word. The expected run length is
$l/(r+1)+r/(l+1)$ by symmetry of gaps. On a fixed merge tree the
interleaving words are independent because assigning ranks recursively
gives a bijection between tuples of words and permutations.
Both rules have child size ratio at most two, so the run length is
at least $j$ with probability at most $2(2/3)^j$ by sampling without
replacement. Hence the variance over all $m-1$ merges is $O(m)$.

For top-down merging put $g_0(m)=m-2+2/(\lceil m/2\rceil+1)$,
the mean cost of a balanced merge, including zero at $m=0,1$.
Let $\bar g_0$ denote linear interpolation. At depth $j$ there are
$2^j$ sizes differing by at most one with mean $m/2^j$, counting
trivial splits at singletons and empty lists. Thus the first sum in
\[
 F(u)=\sum_{j\ge0}2^j\bar g_0(u/2^j)
   +\sum_{\ell\ge1}2^{-\ell}\bigl(\bar g_0(2^\ell u)-2^\ell u\bigr),
 \qquad u>0,
\]
is the exact mean at integers. It is locally finite. The second sum is
bounded by two in absolute value and locally Lipschitz away from zero.
On each fixed compact subinterval of $(0,\infty)$ the slopes of its
summands are $O(2^{-2\ell})$ by the formula for $g_0$.
Reindexing gives $F(2u)=2F(u)+2u$, so
$\Pi(t)=2^{-t}F(2^t)-t$ is periodic and Lipschitz.

For queue merging, give the singleton lists indices $2m-1,\ldots,m$
in queue order. Removing the first two and appending their merge
creates nodes $i=m-1,\ldots,1$ with children $2i+1,2i$, by induction.
The last level fills from the left in increasing index order, so
the two children at a split each have between one and two times the
leaf count of the corresponding unexpanded complete level. This gives
the ratio bound used above. The sum of all merge lengths counts
leaf depths and equals $(p+2)m-2^{p+1}$ for $p=\lfloor\lg m\rfloor$.
Only the ancestors of a last-level fill boundary can be imperfect.
For each $2s=2^{j+1}\le m$, the number of perfect subtrees with $2s$
leaves is $m/(2s)+O(1)$ by counting aligned blocks of length $2s$
in $[m,2m)$. Each saves $2s/(s+1)$ comparisons on average at its
root. Summing, including a bounded error for each imperfect node and
the geometric tail of the main sum, gives
\[
 \E X_m=(p+2-A_q)m-2^{p+1}+O(\lg(m+2)),\qquad
 A_q=\sum_{j\ge0}\frac1{2^j+1}.
\]
The resulting continuous profile
$\Pi(t)=2-\{t\}-2^{1-\{t\}}-A_q$ is Lipschitz, where braces denote
fractional part. This uses the additive correction of~\cite[Theorem~1]{CHC}.
At powers of two the coefficient is $-A_q<-1$, outside the range
of the phase translate in~\cite[eq.~(7)]{ILN}. The tail estimate for
the abstract series allows either bounded profile. The transfer to
queue comparison counts uses the one just derived.

\section{Further questions}
The comparison argument determines the coefficient of $\ln x$ for
the zero profile and its constant translates. For nonconstant profiles
it leaves open how the phase affects that term or smaller terms.
A probability equivalent would require further control beyond
logarithmic error. For finite inputs, the coupling used here loses
precision when probabilities are of order $1/n$ or less. Extending
the range in Theorem~\ref{th:rate} to such thresholds is a separate
question.

\paragraph{AI assistance.}
OpenAI Codex generated the mathematical arguments and manuscript text,
assisted with literature searches, and carried out internal AI reviews.
The contributor reports no human verification of the mathematical
contributions.

\end{document}